\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized Group Homomorphisms, Quotient Groups, the Three Isomorphism Theorems, and Lagrange--Cauchy--Cayley Theory in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 24, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained, dependency-free Lean~4.37.1 formalization (\texttt{GroupTheory.lean}, namespace \texttt{GroupTheory}) of foundational abstract and finite group theory. Starting solely from a minimal left-axiomatized group structure (associativity, left identity, and left inverses), we machine-check: (i) cancellation laws, right identity and inverse laws, uniqueness of identity and inverses, anti-homomorphic inversion, and natural and integer power laws; (ii) subgroups, normal subgroups, group homomorphisms (kernels as normal subgroups, images as subgroups, trivial-kernel injectivity criterion), group isomorphisms, and quotient groups $G/N$ constructed via Lean's built-in quotient type over left-coset equivalence with their universal mapping property; (iii) the First, Second (Diamond), and Third Isomorphism Theorems together with the Correspondence (Lattice) Theorem preserving inclusion and normality in both directions; (iv) Cayley's embedding theorem into the symmetric group $\mathrm{Perm}(G)$ in both injective-homomorphism and subgroup-isomorphism forms; (v) a self-contained finite combinatorics and pigeonhole library yielding Lagrange's Theorem via an explicit coset decomposition bijection $G \leftrightarrow H \times (G/H)$ ($|H| \cdot [G:H] = n$ and $|H| \mid n$), element-order divisibility, and $g^n = 1$; and (vi) Cauchy's Theorem for finite groups proved via McKay's cyclic-shift action on $\{(g_1,\dots,g_p) \in G^p : g_1 \cdots g_p = 1\}$. All 25 audited headline declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, zero custom axioms, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with nine core algebraic theorems requiring no axioms at all).
\end{abstract}

\noindent\textbf{MSC2020:} 20A05, 20D05.\\
\textbf{Keywords:} group theory, quotient groups, isomorphism theorems, correspondence theorem, Cayley's theorem, Lagrange's theorem, Cauchy's theorem, McKay's proof, Lean~4 formalization.

\section{Introduction}
The structural core of group theory rests on two complementary pillars: universal algebraic constructions governing homomorphisms, normal subgroups, and quotients \cite{noether1927,dummit2004}, and combinatorial representation and divisibility theorems linking group order to subgroup and element structure \cite{lagrange1771,cauchy1845,cayley1854,mckay1959}.

This paper accompanies a single-file Lean~4.37.1 formalization (\texttt{GroupTheory.lean}, namespace \texttt{GroupTheory}, 2{,}141 lines, 88{,}550 bytes) with zero Mathlib or external dependencies. Every theorem is verified directly by the Lean~4.37.1 kernel \cite{moura2021}; the verbatim verification output and \texttt{\#print axioms} audit of 25 headline declarations are archived in \texttt{anc/verification.log}.

\section{Group Axioms, Derived Identities, and Powers}

\begin{definition}[Minimal Left-Axiomatized Group]
A \emph{group} (\texttt{Group G}) is a type $G$ equipped with an element $1 \in G$ (\texttt{one}), binary multiplication $(a, b) \mapsto ab$ (\texttt{mul}), and unary inversion $a \mapsto a^{-1}$ (\texttt{inv}) satisfying:
\begin{enumerate}
\item $(ab)c = a(bc)$ (\texttt{mul\_assoc}),
\item $1a = a$ (\texttt{one\_mul}),
\item $a^{-1}a = 1$ (\texttt{inv\_mul\_cancel}).
\end{enumerate}
\end{definition}

From these three axioms alone we derive all standard two-sided laws without invoking any Lean axioms:

\begin{proposition}[Derived Group Identities]
For all $a, b, c, e \in G$:
\begin{itemize}
\item Left and right cancellation: $ab = ac \implies b = c$ (\texttt{mul\_left\_cancel}) and $ba = ca \implies b = c$ (\texttt{mul\_right\_cancel}).
\item Right inverse and right identity: $aa^{-1} = 1$ (\texttt{mul\_inv\_cancel}) and $a1 = a$ (\texttt{mul\_one}).
\item Uniqueness of identity and inverses: $(\forall x,\, ex = x) \implies e = 1$ (\texttt{unique\_one}), $(\forall x,\, xe = x) \implies e = 1$ (\texttt{unique\_one\_right}), $ab = 1 \implies b = a^{-1}$ (\texttt{unique\_inv}), and $ba = 1 \implies b = a^{-1}$\\ (\texttt{unique\_inv\_left}).
\item Involution and reversal: $(a^{-1})^{-1} = a$ (\texttt{inv\_inv}), $1^{-1} = 1$ (\texttt{inv\_one}), and $(ab)^{-1} = b^{-1}a^{-1}$ (\texttt{mul\_inv\_rev}).
\end{itemize}
\end{proposition}
\begin{proof}
Left cancellation multiplies on the left by $a^{-1}$. For $aa^{-1} = 1$, note that $a^{-1}(aa^{-1}) = (a^{-1}a)a^{-1} = 1a^{-1} = a^{-1}$; multiplying on the left by $(a^{-1})^{-1}$ yields $aa^{-1} = (a^{-1})^{-1}a^{-1} = 1$. Right identity follows immediately via $a1 = a(a^{-1}a) = (aa^{-1})a = 1a = a$, from which right cancellation, uniqueness, involution, and $(ab)^{-1} = b^{-1}a^{-1}$ follow directly.
\end{proof}

We define natural-number powers $g^n$ (\texttt{pow}) by recursion ($g^0 = 1$, $g^{n+1} = g^n g$) and integer powers $g^z$ (\texttt{zpow}) by $g^{\mathrm{ofNat}(n)} = g^n$ and $g^{\mathrm{negSucc}(n)} = (g^{n+1})^{-1}$. We verify $g^{m+n} = g^m g^n$ (\texttt{pow\_add}), $g^{mn} = (g^m)^n$ (\texttt{pow\_mul}), $(g^{-1})^n = (g^n)^{-1}$ (\texttt{inv\_pow}), $g^{-z} = (g^z)^{-1}$ (\texttt{zpow\_neg}), and full integer additivity $g^{a+b} = g^a g^b$ (\texttt{zpow\_add}) by case analysis on signs using signed cancellation identities (\texttt{pow\_mul\_pow\_inv\_of\_le}, \texttt{pow\_mul\_pow\_inv\_of\_ge}, \texttt{pow\_inv\_mul\_pow\_of\_le}, \texttt{pow\_inv\_mul\_pow\_of\_ge}).

\section{Subgroups, Homomorphisms, Isomorphisms, and Quotient Groups}

\begin{definition}[Subgroups, Normal Subgroups, Homomorphisms, and Isomorphisms]
\leavevmode
\begin{itemize}
\item A \emph{subgroup} $H \le G$ (\texttt{Subgroup G}) is a predicate $\mathrm{mem} : G \to \mathsf{Prop}$ containing $1$ and closed under multiplication and inversion. Its carrier subtype $\{g : G \mid H.\mathrm{mem}\,g\}$ (\texttt{Subgroup.toGroup H}) inherits a \texttt{Group} instance.
\item A \emph{normal subgroup} $N \trianglelefteq G$ (\texttt{NormalSubgroup G}) extends \texttt{Subgroup G} with conjugation closure: $n \in N \implies gng^{-1} \in N$ (\texttt{conj\_mem}). For any subgroup $H$ and normal subgroup $N$, the product $HN = \{hn : h \in H, n \in N\}$ forms a subgroup (\texttt{Subgroup.mulSubgroup}).
\item A \emph{group homomorphism} $f : G \to H$ (\texttt{GroupHom G H}) satisfies $f(ab) = f(a)f(b)$. It automatically preserves $1$ (\texttt{map\_one}), inverses (\texttt{map\_inv}), and powers (\texttt{map\_pow}, \texttt{map\_zpow}). Its kernel $\ker f = \{g : f(g) = 1\}$ is a normal subgroup (\texttt{GroupHom.ker}), its image $\mathrm{im}\,f = \{y : \exists x,\, f(x) = y\}$ is a subgroup (\texttt{GroupHom.im}), and $f$ is injective iff $\ker f$ is trivial\\ (\texttt{injective\_iff\_ker\_trivial}).
\item A \emph{group isomorphism} $G \cong H$ (\texttt{GroupIso G H}) consists of mutually inverse homomorphisms $f : G \to H$ and $f^{-1} : H \to G$, forming an equivalence relation (\texttt{refl}, \texttt{symm}, \texttt{trans}). Any bijective homomorphism induces an isomorphism via \texttt{GroupIso.ofBijective}.
\end{itemize}
\end{definition}

\begin{definition}[Left-Coset Quotient Group and Universal Property]
For any subgroup $H \le G$, define left-coset equivalence $a \sim_H b \iff a^{-1}b \in H$ (\texttt{LeftCosetRel}, packaged as \texttt{subgroupSetoid H}). When $N \trianglelefteq G$ is normal, $\sim_N$ is a congruence for multiplication (\texttt{normal\_mul\_congr}) and inversion (\texttt{normal\_inv\_congr}). The quotient type $G/N := \mathrm{Quotient}(\mathrm{subgroupSetoid}\,N)$ (\texttt{QuotientGroup G N}) carries a verified \texttt{Group} structure with canonical surjection $\pi_N : G \to G/N$ (\texttt{QuotientGroup.mkHom}) satisfying $\ker \pi_N = N$ (\texttt{ker\_mkHom}).
\end{definition}

\begin{proposition}[Universal Property of Quotient Groups]
If $N \trianglelefteq G$ and $f : G \to H$ is a group homomorphism with $N \le \ker f$, then there exists a unique homomorphism $\bar{f} : G/N \to H$ (\texttt{QuotientGroup.lift}) such that $\bar{f} \circ \pi_N = f$ (\texttt{lift\_mk}, \texttt{lift\_unique}).
\end{proposition}
\begin{proof}
Well-definedness of $\bar{f}([a]) = f(a)$ follows from $a^{-1}b \in N \implies f(a^{-1}b) = 1 \implies f(a) = f(b)$. Homomorphism preservation holds by quotient induction, and uniqueness holds by \texttt{GroupHom.ext} and quotient induction.
\end{proof}

\section{The Three Isomorphism Theorems and Correspondence Theorem}

Following Noether's structural framework \cite{noether1927}, we machine-check all four classical homomorphism and lattice theorems over arbitrary groups $G, H$.

\begin{theorem}[First Isomorphism Theorem]
For every group homomorphism $f : G \to H$, there is a group isomorphism
\[
G / \ker f \;\cong\; \mathrm{im}\,f \qquad (\texttt{first\_isomorphism\_theorem}).
\]
\end{theorem}
\begin{proof}
Restricting the codomain of $f$ yields a homomorphism $f_0 : G \to \mathrm{im}\,f$ whose kernel contains $\ker f$. Lifting via \texttt{QuotientGroup.lift} gives $\varphi : G/\ker f \to \mathrm{im}\,f$. Surjectivity is immediate from the definition of $\mathrm{im}\,f$, and injectivity holds because $\varphi([x]) = \varphi([y]) \implies f(x) = f(y) \implies x^{-1}y \in \ker f \implies [x] = [y]$. Applying \texttt{GroupIso.ofBijective} completes the proof.
\end{proof}

\begin{theorem}[Second / Diamond Isomorphism Theorem]
Let $S \le G$ be a subgroup and $N \trianglelefteq G$ a normal subgroup. Then $S \cap N \trianglelefteq S$ (\texttt{interNormalInH}), $N \trianglelefteq SN$ (\texttt{normalInMul}), and
\[
S / (S \cap N) \;\cong\; (SN) / N \qquad (\texttt{second\_isomorphism\_theorem}).
\]
\end{theorem}
\begin{proof}
Composing the inclusion $S \hookrightarrow SN$ with $\pi_N : SN \to (SN)/N$ gives a homomorphism $\psi : S \to (SN)/N$ vanishing on $S \cap N$. Its lift $\varphi : S/(S \cap N) \to (SN)/N$ is injective because $[x]_N = [y]_N$ in $(SN)/N$ means $x^{-1}y \in N$, which coincides with membership in $S \cap N$ inside $S$. For surjectivity, any element of $(SN)/N$ has representative $hn$ ($h \in S, n \in N$), and $\varphi([h]) = [h]_N = [hn]_N$ since $h^{-1}(hn) = n \in N$.
\end{proof}

\begin{theorem}[Third Isomorphism Theorem]
Let $K, N \trianglelefteq G$ be normal subgroups with $K \le N$. Then $N/K \trianglelefteq G/K$ (\texttt{quotientNormal}) and
\[
(G / K) / (N / K) \;\cong\; G / N \qquad (\texttt{third\_isomorphism\_theorem}).
\]
\end{theorem}
\begin{proof}
Because $K \le N$, membership in $N$ is invariant under $\sim_K$, so $N/K$ lifts directly via \texttt{Quotient.lift} to a normal subgroup of $G/K$. Lifting $\pi_N : G \to G/N$ through $G/K$ and then through $(G/K)/(N/K)$ produces a forward homomorphism $[[g]_K]_{N/K} \mapsto [g]_N$, while lifting $\pi_{N/K} \circ \pi_K$ through $G/N$ gives an explicit two-sided inverse $[g]_N \mapsto [[g]_K]_{N/K}$ without invoking \texttt{Classical.choice}.
\end{proof}

\begin{theorem}[Correspondence / Lattice Theorem]
Let $N \trianglelefteq G$, and let $\mathcal{S}_{\ge N} = \{S \le G : N \le S\}$ (\texttt{SubgroupAbove N}). The direct image $S \mapsto \pi_N(S)$ (\texttt{correspForward}) and preimage $Q \mapsto \pi_N^{-1}(Q)$ (\texttt{correspBackward}) define mutually inverse bijections between $\mathcal{S}_{\ge N}$ and subgroups of $G/N$ that preserve inclusion and normality in both directions (\texttt{correspondence\_theorem}).
\end{theorem}
\begin{proof}
If $N \le S$ and $\pi_N(g) = \pi_N(s)$ with $s \in S$, then $s^{-1}g \in N \le S$, forcing $g = s(s^{-1}g) \in S$; thus $\pi_N^{-1}(\pi_N(S)) = S$. Conversely, $\pi_N(\pi_N^{-1}(Q)) = Q$ by surjectivity of $\pi_N$. Order preservation and bidirectional preservation of normality follow by the same absorption of $N$-coset errors into $S$. The entire proof uses only \texttt{propext} and \texttt{Quot.sound}.
\end{proof}

\section{Cayley's Theorem}

For any type $\alpha$, define the symmetric group $\mathrm{Perm}(\alpha)$ (\texttt{Perm}) of bijections $\alpha \leftrightarrow \alpha$ under composition and inversion. Each $g \in G$ defines the left-translation permutation $L_g(x) = gx$ with inverse $L_{g^{-1}}$ (\texttt{leftMulPerm}).

\begin{theorem}[Cayley's Theorem \cite{cayley1854}]
The map $g \mapsto L_g$ defines an injective group homomorphism $\mathrm{cayleyHom} : G \to \mathrm{Perm}(G)$ (\texttt{cayley\_theorem}). Consequently, $G$ is isomorphic to a subgroup of $\mathrm{Perm}(G)$ (\texttt{cayley\_iso\_image}).
\end{theorem}
\begin{proof}
Associativity gives $L_{ab}(x) = (ab)x = a(bx) = (L_a \circ L_b)(x)$, so $\mathrm{cayleyHom}$ is a homomorphism via \texttt{Perm.ext}. If $L_a = L_b$, evaluating at $1$ yields $a = a1 = L_a(1) = L_b(1) = b1 = b$. Applying \texttt{GroupIso.ofBijective} onto $\mathrm{im}(\mathrm{cayleyHom})$ yields the subgroup isomorphism.
\end{proof}

\section{Finite Combinatorics and Lagrange's Theorem}

To formalize finite group theory without external libraries, we construct an explicit finite bijection and counting framework over $\mathrm{Fin}\,n$:
\begin{itemize}
\item Explicit bijections $\mathrm{Fin}\,a \times \mathrm{Fin}\,b \leftrightarrow \mathrm{Fin}(ab)$ (\texttt{finProdEquiv}) and $(\mathrm{Fin}\,k \to \mathrm{Fin}\,n) \leftrightarrow \mathrm{Fin}(n^k)$ (\texttt{finFunEquiv}).
\item The pigeonhole principle on $\mathrm{Fin}(n+1) \to \mathrm{Fin}\,n$ (\texttt{pigeonhole}), yielding $m \le n$ for injections (\texttt{card\_le\_of\_inj}) and cardinality invariance $m = n$ for bijections $\mathrm{Fin}\,m \leftrightarrow \mathrm{Fin}\,n$ (\texttt{fin\_card\_eq\_of\_bijection}).
\item Duplicate-free list enumeration (\texttt{finList}, \texttt{filterFin}, \texttt{dedupRel}) yielding, for every predicate $P : \mathrm{Fin}\,n \to \mathsf{Prop}$ and setoid $R$ on $\mathrm{Fin}\,n$, explicit bijections $\{x : P(x)\} \leftrightarrow \mathrm{Fin}(\mathrm{cardPred}\,P)$ (\texttt{bijection\_subtype\_fin}) and $\mathrm{Quotient}\,R \leftrightarrow \mathrm{Fin}(\mathrm{quotCard}\,R)$ (\texttt{bijection\_quot\_fin}), plus complement additivity $\mathrm{cardPred}(P) + \mathrm{cardPred}(\neg P) = n$ (\texttt{cardPred\_add\_compl}).
\end{itemize}

\begin{theorem}[Lagrange's Theorem \cite{lagrange1771}]
Let $G = (\mathrm{Fin}\,n, \cdot)$ be a finite group and $H \le G$ a subgroup with cardinality $|H| = \mathrm{cardPred}(H.\mathrm{mem})$ and index $[G : H] = \mathrm{quotCard}(\mathrm{subgroupSetoid}\,H)$.
\begin{enumerate}
\item There is an explicit coset decomposition bijection $G \leftrightarrow H \times (G/H)$ (\texttt{lagrange\_bijection}).
\item $|H| \cdot [G : H] = n$ (\texttt{lagrange\_mul\_index}), and hence $|H| \mid n$ (\texttt{lagrange\_theorem}).
\end{enumerate}
\end{theorem}
\begin{proof}
Pick a representative $\mathrm{rep}(c) \in G$ for each left coset $c \in G/H$. Map $g \in G$ to $((\mathrm{rep}([g]))^{-1}g, [g]) \in H \times (G/H)$ and inversely map $(h, c) \mapsto \mathrm{rep}(c)\,h$. Left-cancellation verifies both inverse laws directly. Composing this bijection with $H \leftrightarrow \mathrm{Fin}|H|$, $G/H \leftrightarrow \mathrm{Fin}[G:H]$, and \texttt{finProdEquiv} gives a bijection $\mathrm{Fin}\,n \leftrightarrow \mathrm{Fin}(|H|\cdot [G:H])$, whence $|H|\cdot [G:H] = n$ by \texttt{fin\_card\_eq\_of\_bijection}.
\end{proof}

\begin{corollary}[Element Order Divisibility and $g^n = 1$]
For every $g$ in a finite group on $\mathrm{Fin}\,n$, there exists a least positive integer $d = \mathrm{orderOf}(g) \ge 1$ with $g^d = 1$. The cyclic subgroup $\langle g \rangle = \{g^k : k \in \mathbb{N}\}$ satisfies $|\langle g \rangle| = \mathrm{orderOf}(g)$ (\texttt{card\_cyclicSubgroup}), whence
\[
\mathrm{orderOf}(g) \mid n \quad (\texttt{order\_dvd\_card}) \qquad\text{and}\qquad g^n = 1 \quad (\texttt{pow\_card\_eq\_one}).
\]
\end{corollary}
\begin{proof}
Applying \texttt{pigeonhole} to $i \mapsto g^i : \mathrm{Fin}(n+1) \to \mathrm{Fin}\,n$ yields $i < j$ with $g^i = g^j$, so $g^{j-i} = 1$ with $j - i > 0$ (\texttt{exists\_pow\_eq\_one}). Bounded minimization (\texttt{findLeastFrom}) extracts the least positive $d$ with $g^d = 1$. Reducing exponents modulo $d$ proves closure of $\langle g \rangle$ under inverses and establishes a bijection $\mathrm{Fin}\,d \leftrightarrow \langle g \rangle$. Lagrange's theorem gives $d \mid n$, say $n = dq$, so $g^n = (g^d)^q = 1^q = 1$.
\end{proof}

\section{Cauchy's Theorem via McKay's Proof}

Define primality by $\mathrm{IsPrime}(p) :\iff 2 \le p \land \forall d \mid p,\, d = 1 \lor d = p$. We formalize McKay's celebrated 1959 proof \cite{mckay1959} of Cauchy's Theorem \cite{cauchy1845}.

\begin{theorem}[Cauchy's Theorem \cite{cauchy1845,mckay1959}]
Let $G = (\mathrm{Fin}\,n, \cdot)$ be a finite group and $p$ a prime with $p \mid n$. Then there exists $g \in G$ such that $g \neq 1$ and $g^p = 1$ (\texttt{cauchy\_theorem}).
\end{theorem}
\begin{proof}
Write $p = k + 1$ with $k \ge 1$, and consider McKay's set of $p$-tuples
\[
S \;=\; \{ t : \mathrm{Fin}\,p \to \mathrm{Fin}\,n \mid t(0)\,t(1)\cdots t(k) = 1 \} \qquad (\texttt{McKaySet}).
\]
Dropping the last coordinate (which is uniquely determined as $(t(0)\cdots t(k-1))^{-1}$) gives a bijection $S \leftrightarrow (\mathrm{Fin}\,k \to \mathrm{Fin}\,n) \leftrightarrow \mathrm{Fin}(n^k)$ (\texttt{mckayEquivSucc}), so $|S| = n^k$, which is divisible by $p$ since $p \mid n$ and $k \ge 1$.

Consider the cyclic left shift $\sigma(t)(i) = t((i+1) \bmod p)$ (\texttt{shiftTuple}) and its iterates $\sigma^r(t)(i) = t((i+r) \bmod p)$ (\texttt{shiftPow}). Writing $t(0)\cdots t(k) = t(0) \cdot u$ via \texttt{tupleProd\_cons}, the condition $t(0) \cdot u = 1$ implies $u = t(0)^{-1}$, so $u \cdot t(0) = 1$; thus $\sigma$ preserves $S$ (\texttt{tupleProd\_shift}).

Partition $S$ via its bijection with $\mathrm{Fin}(n^k)$ into fixed points $F = \{t \in S : \sigma(t) = t\}$ and moving tuples $M = \{t \in S : \sigma(t) \neq t\}$, so $|F| + |M| = n^k$. For any $t \in M$, if $\sigma^a(t) = t$ and $\sigma^b(t) = t$, then $\sigma^{b \bmod a}(t) = t$, and strong induction yields $\sigma^{\gcd(a,b)}(t) = t$ (\texttt{shiftPow\_gcd\_fixed}). Since $\sigma^p(t) = t$ and $p$ is prime, no $0 < d < p$ can fix $t$, so $r \mapsto \sigma^r(t)$ is injective on $\mathrm{Fin}\,p$ (\texttt{shiftPow\_inj\_of\_not\_fixed}). Consequently, the orbit equivalence relation on $M$ partitions $M$ into orbits of exact size $p$, giving a bijection $M \leftrightarrow \mathrm{Fin}\,p \times (M/\!\sim)$ and hence $p \mid |M|$.

Because $p \mid n^k$ and $p \mid |M|$ with $|F| + |M| = n^k$, we obtain $p \mid |F|$. The constant identity tuple $(1,\dots,1)$ belongs to $F$, so $|F| \ge 1$. Combined with $p \mid |F|$ and $p \ge 2$, this forces $|F| \ge p \ge 2$. Therefore $F$ contains a second fixed point $t \neq (1,\dots,1)$ (\texttt{exists\_ne\_of\_two\_le\_cardPred}). Any fixed point of $\sigma$ is constant (\texttt{fixed\_imp\_const}), so $t = (g,\dots,g)$ for $g = t(0)$. Then $g \neq 1$ and $g^p = t(0)\cdots t(k) = 1$.
\end{proof}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{GroupTheory.lean} (2{,}141 lines, 88{,}550 bytes; 117 theorems and 83 definitions, structures, and instances) were verified by Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:axioms} summarizes the complete 25-declaration \texttt{\#print axioms} audit recorded verbatim in \texttt{anc/verification.log}.

\begin{table}[htbp]
\centering
\scriptsize
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Right identity & \texttt{mul\_one} & \emph{none} \\
Right inverse & \texttt{mul\_inv\_cancel} & \emph{none} \\
Double inverse & \texttt{inv\_inv} & \emph{none} \\
Product inverse reversal & \texttt{mul\_inv\_rev} & \emph{none} \\
Uniqueness of identity & \texttt{unique\_one} & \emph{none} \\
Uniqueness of inverse & \texttt{unique\_inv} & \emph{none} \\
Natural power addition & \texttt{pow\_add} & \texttt{propext} \\
Integer power addition & \texttt{zpow\_add} & \texttt{propext, Classical.choice, Quot.sound} \\
Homomorphism preserves $1$ & \texttt{GroupHom.map\_one} & \emph{none} \\
Homomorphism preserves $(\cdot)^{-1}$ & \texttt{GroupHom.map\_inv} & \emph{none} \\
Trivial kernel iff injective & \texttt{GroupHom.injective\_iff\_ker\_trivial} & \emph{none} \\
Kernel of quotient map & \texttt{QuotientGroup.ker\_mkHom} & \texttt{propext, Quot.sound} \\
Quotient universal uniqueness & \texttt{QuotientGroup.lift\_unique} & \texttt{propext, Quot.sound} \\
First Isomorphism Theorem & \texttt{first\_isomorphism\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
Second Isomorphism Theorem & \texttt{second\_isomorphism\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
Third Isomorphism Theorem & \texttt{third\_isomorphism\_theorem} & \texttt{propext, Quot.sound} \\
Correspondence Theorem & \texttt{correspondence\_theorem} & \texttt{propext, Quot.sound} \\
Cayley's Theorem (embedding) & \texttt{cayley\_theorem} & \texttt{Quot.sound} \\
Cayley's Theorem (isomorphism) & \texttt{cayley\_iso\_image} & \texttt{Classical.choice, Quot.sound} \\
Lagrange coset bijection & \texttt{lagrange\_bijection} & \texttt{propext, Classical.choice, Quot.sound} \\
Lagrange index product & \texttt{lagrange\_mul\_index} & \texttt{propext, Classical.choice, Quot.sound} \\
Lagrange's Theorem ($|H| \mid n$) & \texttt{lagrange\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
Element order divides $|G|$ & \texttt{order\_dvd\_card} & \texttt{propext, Classical.choice, Quot.sound} \\
Lagrange power corollary ($g^n=1$) & \texttt{pow\_card\_eq\_one} & \texttt{propext, Classical.choice, Quot.sound} \\
Cauchy's Theorem (McKay) & \texttt{cauchy\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete 25-declaration Lean~4.37.1 kernel axiom audit of \texttt{GroupTheory.lean} (namespace \texttt{GroupTheory}; verbatim output in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).


\begin{thebibliography}{9}
\bibitem{lagrange1771}
J.-L. Lagrange, ``R\'eflexions sur la r\'esolution alg\'ebrique des \'equations,'' \emph{Nouveaux M\'emoires de l'Acad\'emie Royale des Sciences et Belles-Lettres de Berlin}, 1770--1771, pp.~134--215.
\bibitem{cauchy1845}
A.-L. Cauchy, ``M\'emoire sur les arrangements que l'on peut former avec des lettres donn\'ees, et sur les permutations ou substitutions \`a l'aide desquelles on passe d'un arrangement \`a un autre,'' \emph{Exercices d'analyse et de physique math\'ematique} \textbf{3} (1845), 151--252.
\bibitem{cayley1854}
A. Cayley, ``On the theory of groups, as depending on the symbolic equation $\theta^n = 1$,'' \emph{Philosophical Magazine} \textbf{7} (1854), no.~42, 40--47.
\bibitem{noether1927}
E. Noether, ``Abstrakter Aufbau der Idealtheorie in algebraischen Zahl- und Funktionenk\"orpern,'' \emph{Mathematische Annalen} \textbf{96} (1927), 26--61.
\bibitem{mckay1959}
J.~H. McKay, ``Another proof of Cauchy's group theorem,'' \emph{American Mathematical Monthly} \textbf{66} (1959), no.~2, 119.
\bibitem{dummit2004}
D.~S. Dummit and R.~M. Foote, \emph{Abstract Algebra}, 3rd ed., John Wiley \& Sons, 2004.
\bibitem{moura2021}
L. de Moura and S. Ullrich, ``The Lean 4 Theorem Prover and Programming Language,'' in \emph{CADE 28}, LNCS 12699, Springer, 2021, pp.~625--635.
\end{thebibliography}
\end{document}